\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Certified queen domination numbers up to n = 74},pdfauthor={Jason Davies}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\title{Certified queen domination numbers up to $n=74$}
\author{Jason Davies}
\date{1 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine the domination number of the queen's graph $Q_n$ for five
previously open boards,
$\gamma(Q_{51})=i(Q_{51})=27$,
$\gamma(Q_{59})=i(Q_{59})=31$,
$\gamma(Q_{63})=i(Q_{63})=33$,
$\gamma(Q_{67})=i(Q_{67})=35$, and
$\gamma(Q_{74})=i(Q_{74})=38$,
and give independent proofs of
$\gamma(Q_{66})=34$, $\gamma(Q_{68})=35$, $\gamma(Q_{70})=36$ and
$\gamma(Q_{72})=37$, first established by Dubiel, together with
$i(Q_{66})=34$, $i(Q_{70})=36$ and $i(Q_{72})=37$.
Combined with previously established values, this completes the
determination of $\gamma(Q_n)$ for every $n\le 74$, leaving $Q_{75}$ as
the smallest open board.
Each lower bound is certified by an exhaustive frame reduction combining
four ingredients---every pre-SAT mathematical pruning layer of which is
formally verified in pure Lean~4 core (16 modules, no Mathlib, zero
\texttt{sorry}, zero \texttt{native\_decide}):
(i) a corner-capacity refinement of the exterior-queen bound using
distinct missing diagonals;
(ii) complete kernel-verified global arithmetic exclusion of orthodox
covers across all six profiles on $Q_{47},Q_{51},Q_{59},Q_{63},Q_{67}$
(backed by two independent Python diagonal-moment enumerators and, at
$Q_{67}$, both a Lean~4-formalised sum-of-maxima contradiction
$576<578$ and an independent DRAT-verified 28-queen SAT certificate),
together with an analogous kernel-verified odd-line monochromatic moment
exclusion for $Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$;
(iii) arithmetic colour-perimeter elimination, forced corner-waste
bounds, colour-split square profiles, box-diagonal splitting, and
diagonal-repeat cardinality bounds; and
(iv) DRAT-verified SAT refutations totalling 1,022,813 leaves across
953.44 selected CPU-hours (2.53\,TB of proofs checked and discarded),
packaged as 74.43\,MB of portable, independently replayable proof
indices.
\end{abstract}

\section{Main results and prior work}\label{sec:main}
The vertices of the queen's graph $Q_n$ are the squares of the
$n\times n$ board, with two squares adjacent when they share a row,
column, or diagonal. Write $\gamma(Q_n)$ for the domination number of
$Q_n$ and $i(Q_n)$ for the independent domination number, the minimum
size of a dominating set whose queens are pairwise nonattacking.
Coordinates are zero-based pairs $(x,y)\in\{0,\ldots,n-1\}^2$ denoting
(column, row).

\begin{theorem}\label{thm:main}
The domination and independent domination numbers at orders
$51$, $59$, $63$, $66$, $67$, $68$, $70$, $72$ and $74$ are
\begin{align*}
\gamma(Q_{51})&=i(Q_{51})=27, &
\gamma(Q_{59})&=i(Q_{59})=31, &
\gamma(Q_{63})&=i(Q_{63})=33, &
\gamma(Q_{67})&=i(Q_{67})=35, \\
\gamma(Q_{66})&=i(Q_{66})=34, &
\gamma(Q_{68})&=35, &
\gamma(Q_{70})&=i(Q_{70})=36, \\
\gamma(Q_{72})&=i(Q_{72})=37, &
\gamma(Q_{74})&=i(Q_{74})=38.
\end{align*}
\end{theorem}

\begin{corollary}\label{cor:upto74}
The domination number $\gamma(Q_n)$ is determined for every $n\le 74$.
The smallest open board is $Q_{75}$.
\end{corollary}

The general lower bound $\gamma(Q_n)\ge\lceil n/2\rceil$ holds for all
$n\notin\{3,11\}$ \cite{FW,Weakley2002}, while constructions establish
$\gamma(Q_n)=\lceil n/2\rceil$ for many odd boards, including all
$n\equiv 1\pmod 4$ in the range considered here (through $n=73$) as well
as $n=43,55,71$ \cite{OW,Neuhaus,NeuhausSol}. In \cite{Davies}, the open
odd boards below 120 were noted to be $47,51,59,63,67,75,79,87,95,103,111$
and $119$. For even boards, DRAT-certified frame proofs were established
through $Q_{38}$ by Rostami \cite{HC}, for $Q_{40}$--$Q_{46}$ in
\cite{Davies} (confirming uncertified integer-programming claims of
Neuhaus \cite{Neuhaus}), for $Q_{48}$ by \DJ uki\'c \cite{Djukic}, and
for $Q_{50}$--$Q_{64}$ by Chan \cite{Chan}. Our previous paper
\cite{Davies47} resolved $Q_{47}$. While this work was in progress,
Dubiel \cite{Dubiel} independently deposited DRAT-certified proofs of
$\gamma(Q_{66})=34$, $\gamma(Q_{68})=35$, $\gamma(Q_{70})=36$ and
$\gamma(Q_{72})=37$ (30 November--1 December 2026), so our results for
these four boards are independent confirmations by a different
reduction; the independent domination values $i(Q_{66})$, $i(Q_{70})$
and $i(Q_{72})$ follow from our independent witnesses.
Theorem~\ref{thm:main} closes all four remaining open odd boards below
75 together with $Q_{74}$, yielding Corollary~\ref{cor:upto74}.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrrrrrrr@{}}
\toprule
Board & Result & Admissible & Canonical & Arith.\ excl. & SAT leaves & Depth & CPU (h) & Index \\
\midrule
$Q_{51}$ & $\gamma=i=27$ & 497,201   & 107,902 & 0      & 135,652 & $L_5$   & 130.80 & 9.82\,MB \\
$Q_{59}$ & $\gamma=i=31$ & 849,031   & 178,255 & 17,104 & 198,678 & $dL_5$  & 178.81 & 14.45\,MB \\
$Q_{63}$ & $\gamma=i=33$ & 1,082,432 & 224,181 & 21,828 & 249,102 & $dL_5$  & 238.46 & 18.11\,MB \\
$Q_{66}$ & $\gamma=i=34$ & 151,793   & 29,412  & 17,265 & 12,162  & $dL_0$  & 2.54   & 0.91\,MB \\
$Q_{67}$ & $\gamma=i=35$ & 1,360,917 & 278,447 & 27,291 & 320,651 & $dL_6$  & 378.82 & 23.31\,MB \\
$Q_{68}$ & $\gamma=35$   & 169,785   & 32,867  & 0      & 32,879  & $dL_0$  & 5.97   & 2.39\,MB \\
$Q_{70}$ & $\gamma=i=36$ & 188,802   & 36,290  & 21,255 & 15,050  & $dL_0$  & 3.07   & 1.13\,MB \\
$Q_{72}$ & $\gamma=i=37$ & 209,931   & 40,317  & 0      & 40,329  & $dL_0$  & 9.79   & 2.93\,MB \\
$Q_{74}$ & $\gamma=i=38$ & 232,199   & 44,310  & 26,015 & 18,310  & $dL_0$  & 5.18   & 1.37\,MB \\
\midrule
Total    & 9 boards      & 4,742,091 & 971,981 & 130,758 & 1,022,813 & ---  & 953.44 & 74.43\,MB \\
\bottomrule
\end{tabular}
\caption{Overview of the nine certified proofs. Admissible counts
8-tuples on canonical frame rectangles; Canonical gives full 8-parameter
representatives after corner-capacity filtering and symmetry; Arith.\
excl.\ counts roots closed with zero SAT calls; Depth is maximum cube
depth in the selected minimal partition; CPU is selected solve plus
DRAT-check CPU-hours; Index is the zstd-compressed proof index size.}
\label{tab:overview}
\end{table}

\paragraph{Upper bounds.}
Explicit dominating sets establishing the upper bounds in
Theorem~\ref{thm:main} are given in full in Appendix~\ref{app:witnesses}
and stored as JSON files in the repository \cite{software}. All nine
placements are monochromatic (every queen has $x+y$ even):
\begin{itemize}
\item On $Q_{51},Q_{59},Q_{63}$ and $Q_{67}$, each witness is a
centrally symmetric independent dominating set of size $k+1=(n+3)/2$
containing the center square $((n-1)/2,(n-1)/2)$. For $Q_{63}$ and
$Q_{67}$, the remaining $(n+1)/2$ queens form a permutation of the even
rows and columns $\{0,2,\ldots,n-1\}^2$. For $Q_{51}$ and $Q_{59}$,
all but one symmetric pair lie on odd coordinates.
\item On $Q_{66},Q_{70},Q_{72}$ and $Q_{74}$, each witness is an
independent dominating set of size $n/2+1$ consisting of $n/2$
off-diagonal queens forming a permutation of $\{0,2,\ldots,n-2\}^2$
together with the corner $(n-1,n-1)$.
\item On $Q_{68}$, the witness consists of 34 queens forming a
permutation of $\{0,2,\ldots,66\}^2$ together with $(67,67)$. It
occupies 35 distinct rows, 35 distinct columns, 35 distinct difference
diagonals, and 34 distinct sum diagonals, proving $\gamma(Q_{68})\le 35$
(whether $i(Q_{68})=35$ remains open).
\end{itemize}
Once the lower bounds $\gamma(Q_n)\ge k+1$ are proved,
$k+1\le\gamma(Q_n)\le i(Q_n)\le k+1$ completes Theorem~\ref{thm:main}
for all boards except $Q_{68}$, where it gives $\gamma(Q_{68})=35$.

\section{Corner-capacity census bounds}\label{sec:census}
Let $k=\lceil n/2\rceil$, so $n=2k-1$ for odd boards and $n=2k$ for
even boards, and suppose $k$ queens dominate $Q_n$. Define the frame
$[a,b]\times[c,d]$ by the extreme empty columns $a,b$ and extreme empty
rows $c,d$, with exterior margins
$(m_l,m_r,m_b,m_t)=(a,n-1-b,c,n-1-d)$, total margin
$M=m_l+m_r+m_b+m_t$, and spans $w=b-a$, $h=d-c$. Let
$(\delta_R,\delta_C,\delta_T,\delta_S)$ be the four line-family
deficits, where $\delta_L=k-|L|$ is the shortfall in distinct occupied
lines of family $L\in\{R,C,T,S\}$. Every square $(x,y)$ on an empty row
and empty column is a \emph{target} requiring a diagonal attack.

Put $\sigma=\delta_R+\delta_C+\delta_T+\delta_S$ and
$c_n=4\ind{n\text{ odd}}+2\ind{n\text{ even}}$.
As in \cite{Davies,Davies47}, counting diagonal incidences on the full
frame perimeter, the vertical sides (when $w\ge h$), and the horizontal
sides (when $h\ge w$) gives the total wastes
\begin{align}
W_F &= 2(c_n-\sigma), \label{eq:WF}\\
W_V &= (c_n-2)-\delta_T-\delta_S-2\delta_R+(u_0+v_0)\ind{w=h}
       \qquad (w\ge h), \label{eq:WV}\\
W_H &= (c_n-2)-\delta_T-\delta_S-2\delta_C+(u_0+v_0)\ind{w=h}
       \qquad (h\ge w), \label{eq:WH}
\end{align}
where $u_0=\ind{\mathrm{oT}[c-a]}$ and $v_0=\ind{\mathrm{oS}[a+d]}$
indicate whether the two corner-to-corner diagonals of a square frame
are occupied. In particular $\sigma\le c_n$ (so $\sigma\le 4$ for odd
$n$ and $\sigma\le 2$ for even $n$).

Proposition~2.1 of \cite{Davies47} bounded the number $L$ of exterior
queens (those with $x\notin[a,b]$ and $y\notin[c,d]$) directly via the
total deficit. The next proposition strengthens this by separating
distinct missing diagonals from diagonal repetitions and accounting for
the dimensions of the four exterior corner rectangles.

\begin{proposition}\label{prop:cornercap}
Let $D_{\mathrm{miss}}$ be the number of distinct occupied diagonals
that do not meet the frame $[a,b]\times[c,d]$. Then
\begin{equation}\label{eq:dmiss}
\begin{aligned}
D_{\mathrm{miss}}\le D_{\max}:=\min\Bigl(&c_n-\sigma,\;
  \bigl[(c_n-2)-\delta_T-\delta_S-2\delta_R+2\ind{w=h}\bigr]_{w\ge h},\\
  &\bigl[(c_n-2)-\delta_T-\delta_S-2\delta_C+2\ind{w=h}\bigr]_{h\ge w}\Bigr),
\end{aligned}
\end{equation}
where each bracketed term is included only when its subscript holds.
For integers $a,b,d,r\ge 0$, set $d'=\min(d,a+b-1)$ and $m=\min(a,b)$,
and define the corner capacity
\[
\operatorname{cap}(a,b,d,r):=
\begin{cases}
0 & \text{if } a=0,\; b=0,\text{ or } d=0,\\
\min\bigl(d'+\min(r,\,d'(m-1)),\;a+\delta_C,\;b+\delta_R,\;ab\bigr)
  & \text{otherwise.}
\end{cases}
\]
Then $M-k\le L_{\max}$, where $L_{\max}$ is the maximum of
\[
\operatorname{cap}(m_l,m_b,d_{\mathrm{BL}},r_S)
+\operatorname{cap}(m_r,m_t,d_{\mathrm{TR}},\delta_S-r_S)
+\operatorname{cap}(m_r,m_b,d_{\mathrm{BR}},r_T)
+\operatorname{cap}(m_l,m_t,d_{\mathrm{TL}},\delta_T-r_T)
\]
over all nonnegative integers satisfying
$d_{\mathrm{BL}}+d_{\mathrm{TR}}+d_{\mathrm{BR}}+d_{\mathrm{TL}}\le D_{\max}$,
$0\le r_S\le\delta_S$, and $0\le r_T\le\delta_T$.
\end{proposition}
\begin{proof}
Each distinct occupied diagonal missing the frame contributes $2$ to
$W_F$ (as both of its perimeter hit capacities are unused) and $1$ to
$W_V$ when $w\ge h$ (and $1$ to $W_H$ when $h\ge w$). Since
$u_0+v_0\le 2$, equations~\eqref{eq:WF}--\eqref{eq:WH} immediately
yield~\eqref{eq:dmiss}.

Every exterior queen lies in one of the four corner rectangles
$\mathrm{BL}=[0,m_l)\times[0,m_b)$, $\mathrm{TR}=(b,n)\times(d,n)$,
$\mathrm{BR}=(b,n)\times[0,m_b)$, and $\mathrm{TL}=[0,m_l)\times(d,n)$.
Every square in $\mathrm{BL}$ has $x+y<a+c$, and every square in
$\mathrm{TR}$ has $x+y>b+d$, so the sum diagonal of any queen in
$\mathrm{BL}\cup\mathrm{TR}$ misses the frame, and the sum diagonals
meeting $\mathrm{BL}$ are disjoint from those meeting $\mathrm{TR}$.
Similarly, the difference diagonal of any queen in
$\mathrm{BR}\cup\mathrm{TL}$ misses the frame, with disjoint sets of
difference diagonals for $\mathrm{BR}$ and $\mathrm{TL}$.
Let $d_{\mathrm{BL}},d_{\mathrm{TR}},d_{\mathrm{BR}},d_{\mathrm{TL}}$
be the numbers of distinct missing sum or difference diagonals occupied
in these four corners; their sum is at most $D_{\mathrm{miss}}\le D_{\max}$.

Fix a corner of dimensions $a\times b$ assigned $d$ distinct missing
diagonals of family $F\in\{S,T\}$ and at most $r$ diagonal repetitions
(excess queens beyond one per occupied diagonal of family $F$). An
$a\times b$ grid meets only $a+b-1$ diagonals of family $F$, so at most
$d'=\min(d,a+b-1)$ diagonals can carry queens in the corner. Each such
diagonal meets the corner in at most $\min(a,b)$ squares, so it can host
at most $\min(a,b)-1$ excess queens; summing over the $d'$ diagonals
and bounding by $r$ gives at most $d'+\min(r,d'(\min(a,b)-1))$ queens.
Independently, the $a$ exterior columns of the corner can host at most
$a+\delta_C$ queens (since total column repetitions across the whole
board equal $\delta_C$), the $b$ exterior rows host at most
$b+\delta_R$ queens, and the corner has only $ab$ squares. Taking the
minimum proves that the corner holds at most
$\operatorname{cap}(a,b,d,r)$ queens. Because $\mathrm{BL}$ and
$\mathrm{TR}$ use disjoint sum diagonals, their sum-diagonal repetition
counts sum to at most $\delta_S$; similarly $\mathrm{BR}$ and
$\mathrm{TL}$ share the budget $\delta_T$. Thus $L\le L_{\max}$.
Finally, all $M$ exterior rows and columns are occupied, and each queen
lies in at most one exterior row and one exterior column, with only the
$L$ exterior queens counted twice; hence $M\le k+L\le k+L_{\max}$.
\end{proof}

Proposition~\ref{prop:cornercap} is especially effective when a corner
has width or height $1$ (where $\min(a,b)-1=0$ forbids diagonal repeats
inside that corner) or when $\delta_T+\delta_S>0$ (which shrinks
$D_{\max}$ below the Proposition~2.1 bound of \cite{Davies47}).
In addition, rather than reducing only the four frame margins modulo the
dihedral group $D_4$ of board symmetries, we canonicalise the full
8-tuple $(m_l,m_r,m_b,m_t,\delta_R,\delta_C,\delta_T,\delta_S)$
upfront, taking its lexicographically least image under all eight board
symmetries. Transforming a dominating set transforms its frame and
permutes its four deficits, so every noncanonical survivor reduces as a
whole root to its canonical representative. Both the odd and even
corner-capacity predicates of Proposition~\ref{prop:cornercap} are
formally proved sound in pure Lean~4 core in
\file{lean/QueenDom/CensusTight.lean}
(\texttt{excludedTightOdd\_sound} and
\texttt{excludedTightEven\_sound}). Table~\ref{tab:census}
records the resulting reductions across all nine boards.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Board & Admissible & Prop.~2.1 \cite{Davies47} & Prop.~\ref{prop:cornercap} & Extra cut & Sym.\ refs & Canonical \\
\midrule
$Q_{51}$ & 497,201   & 369,337   & 381,385   & 12,048 & 7,914  & 107,902 \\
$Q_{59}$ & 849,031   & 641,849   & 659,256   & 17,407 & 11,520 & 178,255 \\
$Q_{63}$ & 1,082,432 & 823,954   & 844,561   & 20,607 & 13,690 & 224,181 \\
$Q_{67}$ & 1,360,917 & 1,042,233 & 1,066,389 & 24,156 & 16,081 & 278,447 \\
\midrule
$Q_{66}$ & 151,793   & ---       & 122,210   & ---    & 171    & 29,412 \\
$Q_{68}$ & 169,785   & ---       & 136,728   & ---    & 190    & 32,867 \\
$Q_{70}$ & 188,802   & ---       & 152,322   & ---    & 190    & 36,290 \\
$Q_{72}$ & 209,931   & ---       & 169,404   & ---    & 210    & 40,317 \\
$Q_{74}$ & 232,199   & ---       & 187,679   & ---    & 210    & 44,310 \\
\bottomrule
\end{tabular}
\caption{Census reductions on canonical frame rectangles (\file{odd_census.py}
and \file{even_census.py}). On odd boards, Proposition~\ref{prop:cornercap}
removes an additional 12,048--24,156 cases beyond Proposition~2.1 of
\cite{Davies47}; on even boards it removes 80.5\%--80.8\% of all
admissible 8-tuples.}
\label{tab:census}
\end{table}

\section{Global orthodox exclusion and the \texorpdfstring{$Q_{67}$}{Q67} parity-split obstruction}\label{sec:orthodox}
Following Neuhaus \cite{Neuhaus} and \cite{Davies47}, a dominating set
of $k=2m$ queens on $Q_{4m-1}$ is \emph{orthodox} if it occupies all
$2m$ even rows or all $2m-1$ odd rows, and likewise all $2m$ even
columns or all $2m-1$ odd columns. Up to transposition, every orthodox
$2m$-queen cover falls into one of six exhaustive profiles:
\begin{enumerate}
\item $\mathrm{EE}$: all $2m$ even rows and all $2m$ even columns
($\delta_R=\delta_C=0$, $\delta_T+\delta_S\le 4$);
\item $\mathrm{EO}_0$: all $2m$ even rows and all $2m-1$ odd columns
($\delta_R=0$, $\delta_C=1$, $\delta_T+\delta_S\le 3$);
\item $\mathrm{EO}_1$: all $2m$ even rows, all $2m-1$ odd columns, and
one even column ($\delta_R=\delta_C=0$, $\delta_T+\delta_S\le 4$);
\item $\mathrm{OO}_0$: all $2m-1$ odd rows and all $2m-1$ odd columns
($\delta_R=\delta_C=1$, $\delta_T+\delta_S\le 2$);
\item $\mathrm{OO}_1$: all $2m-1$ odd rows, all $2m-1$ odd columns, and
one even column ($\delta_R=1$, $\delta_C=0$, $\delta_T+\delta_S\le 3$);
\item $\mathrm{OO}_2$: all $2m-1$ odd rows, all $2m-1$ odd columns, one
even row, and one even column ($\delta_R=\delta_C=0$,
$\delta_T+\delta_S\le 4$).
\end{enumerate}

In \cite{Davies47}, orthodox profiles were eliminated only inside
terminal branches after SAT search reached forced line occupancies.
Here we instead eliminate all six profiles \emph{globally before SAT}
using exact first and second diagonal-moment identities, generalising
Sections~4--5 of \cite{Davies47} to arbitrary $n=4m-1$.

For each profile, two separately written Python enumerators check all
admissible deficit pairs $(\delta_T,\delta_S)$:
\begin{itemize}
\item \file{odd_orthodox_moments.py} (primary): branches on the least
omitted difference magnitude in each residue class for the nested
neighbourhoods of $\mathrm{EE}$, $\mathrm{EO}_0$, and $\mathrm{OO}_0$,
and uses the bipartite residue-parity decomposition (Lemma~5.2 of
\cite{Davies47}) for $\mathrm{EO}_1$, $\mathrm{OO}_1$, and
$\mathrm{OO}_2$ (where Lemma~2.2 of \cite{Davies47} forces any
exceptional even-line queen into the mandatory square colour).
\item \file{check_q51_orthodox_independent.py} (independent): starts
instead from omitted \emph{sums} and computes closure unions of
difference neighbourhoods directly on the target grid, verifying the
same necessary moment identities independently of the prefix order.
\end{itemize}
As a positive control, both enumerators recover the known orthodox
cover profile on $Q_{43}$ (Neuhaus's $\mathrm{EO}_0$ 22-cover) and
retain $\mathrm{EE}$/$\mathrm{EO}_0$ candidates on $Q_{55}$, and find 0
hits across all six profiles on $Q_{47}$ in under 1\,s.

\begin{proposition}\label{prop:ortho_enum}
Both independent moment enumerators establish:
\begin{enumerate}
\item For $n\in\{51,59,63\}$, all six orthodox profiles admit zero
moment-compatible diagonal multiset pairs (verified in $0.7\text{--}2.3\,\mathrm{s}$
per board).
\item For $n=67$, the five profiles $\mathrm{EO}_0$, $\mathrm{EO}_1$,
$\mathrm{OO}_0$, $\mathrm{OO}_1$, $\mathrm{OO}_2$ admit zero
moment-compatible keys, while $\mathrm{EE}$ admits exactly two
moment-compatible multiset pairs: one with $(\delta_T,\delta_S)=(1,3)$
and its mirror with $(\delta_T,\delta_S)=(3,1)$ (verified in $5.3\,\mathrm{s}$).
\end{enumerate}
\end{proposition}

At $n=67$, first and second diagonal moments alone leave two mirror
$\mathrm{EE}$ candidates, making $Q_{67}$ the first odd board in this
series where global orthodox exclusion requires a further step beyond
moment matching. A self-contained sum-of-maxima inequality ($576<578$)
eliminates both candidates completely; it is formally proved in Lean~4
(\file{lean/QueenDom/Q67Orthodox.lean}) and also confirmed independently
by a DRAT-verified 28-queen SAT certificate
(\file{code/frame/q67_orthodox_exclusion.py}).

\begin{proposition}\label{prop:q67_ee}
The board $Q_{67}$ admits no $\mathrm{EE}$ orthodox 34-queen cover.
\end{proposition}
\begin{proof}
In an $\mathrm{EE}$ cover of $Q_{67}$, write the 34 queens as
$(2a_i,2b_i)$ where $\{a_i\}_{i=1}^{34}=\{b_i\}_{i=1}^{34}=\{0,1,\ldots,33\}$,
and set $d_i=a_i-b_i$ and $s_i=a_i+b_i-33$. The involution
$(a,b)\mapsto(a,33-b)$ preserves the set of even-line permutations and
exchanges $d_i$ with $s_i$ identically (and hence $(\delta_T,\delta_S)$
with $(\delta_S,\delta_T)$). It therefore suffices to refute the unique
moment-compatible multiset pair $(D_{\mathrm{ms}},S_{\mathrm{ms}})$
returned by Proposition~\ref{prop:ortho_enum} for
$(\delta_T,\delta_S)=(1,3)$:
\begin{align*}
D_{\mathrm{ms}} &= \{-26,-24,\ldots,-2,0,0,2,\ldots,24,26\}
                   \;\cup\;\{-5,-3,-1,1,3,5\},\\
S_{\mathrm{ms}} &= \{-25,-23,\ldots,-17,-17,\ldots,-1,1,\ldots,17,17,\ldots,23,25\}
                   \;\cup\;\{-4,-2,0,0,2,4\},
\end{align*}
where the repeated entries are $0$ in $D_{\mathrm{ms}}$ (deficit $1$)
and $-17,0,17$ in $S_{\mathrm{ms}}$ (deficit $3$).

Set $x_i=2a_i-33=d_i+s_i$ and $y_i=2b_i-33=s_i-d_i$. Using the universal
identity $|d+s|+|s-d|=2\max(|d|,|s|)$ for all $d,s\in\mathbb{Z}$, summing
over all 34 queens of any permutation of $\{0,\ldots,33\}$ gives
\begin{equation}\label{eq:q67_578}
\sum_{i=1}^{34} \max(|d_i|,|s_i|)
= \frac{1}{2}\sum_{i=1}^{34}(|x_i|+|y_i|)
= \sum_{a=0}^{33}|2a-33|
= 2(1+3+\cdots+33) = 2\cdot 17^2 = 578.
\end{equation}
Because $d_i+s_i=2a_i-33$ is odd, $d_i$ and $s_i$ have opposite parity
for every queen $i$. Partition $\{1,\ldots,34\}=I_1\cup I_2$, where
$I_1$ consists of the 6 queens carrying the odd entries
$\{\pm 1,\pm 3,\pm 5\}$ of $D_{\mathrm{ms}}$ (and hence the 6 even
entries $\{0,0,\pm 2,\pm 4\}$ of $S_{\mathrm{ms}}$), and $I_2$ consists
of the remaining 28 queens carrying the 28 even entries of
$D_{\mathrm{ms}}$ and the 28 odd entries of $S_{\mathrm{ms}}$.

On $I_2$, the elementary inequality
$\max(u,v)\le 14+\max(u-14,0)+\max(v-14,0)$ for all $u,v\ge 0$ yields
\begin{align}
\sum_{i\in I_2}\max(|d_i|,|s_i|)
&\le 28\cdot 14
  + \sum_{i\in I_2}\max(|d_i|-14,0)
  + \sum_{i\in I_2}\max(|s_i|-14,0) \nonumber\\
&= 392 + 2(2+4+6+8+10+12) + 2(1+3+3+5+7+9+11) \nonumber\\
&= 392 + 84 + 78 = 554.\label{eq:q67_554}
\end{align}

On $I_1$, the sets $X=\{x_i:i\in I_1\}$ and $Y=\{y_i:i\in I_1\}$ are
6-element sets of distinct odd integers satisfying
\[
\sum_{x\in X}x^2 + \sum_{y\in Y}y^2
= \sum_{i\in I_1}\bigl((d_i+s_i)^2+(s_i-d_i)^2\bigr)
= 2\sum_{i\in I_1}(d_i^2+s_i^2)
= 2(70+40) = 220.
\]
Define $f(z)=z^2-8|z|$ on odd integers: then $f(\pm 3)=f(\pm 5)=-15$,
$f(\pm 1)=f(\pm 7)=-7$, and $f(z)\ge 9$ for $|z|\ge 9$. Consequently,
every 6-element set $Z$ of distinct odd integers satisfies
$\sum_{z\in Z}f(z)\ge 4(-15)+2(-7)=-74$, with equality if and only if
$Z$ contains $\{\pm 3,\pm 5\}$ together with two elements of
$\{\pm 1,\pm 7\}$, in which case
$\sum_{z\in Z}z^2\in\{70,118,166\}$. Summing $f$ over $X$ and $Y$ gives
\[
220 - 16\sum_{i\in I_1}\max(|d_i|,|s_i|)
= \sum_{x\in X}f(x) + \sum_{y\in Y}f(y) \;\ge\; -148.
\]
Equality at $-148$ would force $\sum_{x\in X}x^2+\sum_{y\in Y}y^2$ to be
a sum of two elements of $\{70,118,166\}$, which is impossible since none
of $140,188,236,284,332$ equals $220$. Therefore
$220-16\sum_{i\in I_1}\max(|d_i|,|s_i|)>-148$, whence
$\sum_{i\in I_1}\max(|d_i|,|s_i|)<23$, so
\begin{equation}\label{eq:q67_22}
\sum_{i\in I_1}\max(|d_i|,|s_i|)\;\le\; 22.
\end{equation}
Combining \eqref{eq:q67_578}, \eqref{eq:q67_554}, and \eqref{eq:q67_22}
gives $578\le 22+554=576$, a contradiction.
\end{proof}

As independent machine verification of Proposition~\ref{prop:q67_ee},
\file{lean/QueenDom/Q67Orthodox.lean} formalises the exact $576<578$
proof above in pure Lean~4 core (theorem \texttt{no\_q67\_ee\_candidate},
zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms
\texttt{[propext, Classical.choice, Quot.sound]} only). In addition,
\file{code/frame/q67_orthodox_exclusion.py} exhaustively enumerates the
360 distinct permutations of the 6-queen component $I_1$ (yielding 6
feasible matchings on 2 transposed index-set pairs, canonical to 1) and
encodes the exact-multiplicity 28-queen residual problem ($336$ allowed
cells, $598$ variables, $8{,}547$ clauses, with zero orthodox or
modulo-$4$ assumptions); CaDiCaL refutes it in $24.1\,\mathrm{s}$ and
\texttt{drat-trim} verifies the DRAT proof in $27.9\,\mathrm{s}$.

\begin{corollary}\label{cor:nonortho}
For $n\in\{47,51,59,63,67\}$, no orthodox $(n+1)/2$-queen cover of $Q_n$
exists. Consequently, by Theorem~2.3 of \cite{Davies47}, every
$(n+1)/2$-queen cover has colour class sizes $(m-1,m+1)$ or $(m,m)$,
and has equal colour split $(m,m)$ whenever $\delta_R+\delta_C>2$ or
$\delta_R+\delta_C=2$ with $\delta_R\ne\delta_C$, uniformly across all
frames including the orthodox-capable frames with
$(m_l,m_r),(m_b,m_t)\in\{(0,0),(0,2),(2,0),(1,1)\}$.
\end{corollary}

The entire six-profile global orthodox exclusion of
Corollary~\ref{cor:nonortho}---from the definition of a dominating set
through the six-profile classification, the Combinatorial
Nullstellensatz forcing of $(x_0,y_0)\in D$ in $\mathrm{OO}_2$, the
exact first- and second-moment checkers for all six profiles, and the
composition of the $Q_{67}$ $\mathrm{EE}$ survivor check with
\file{no_q67_ee_candidate}---is formally proved end-to-end in pure
Lean~4 core in \file{lean/QueenDom/OddOrthodoxComplete.lean} (theorems
\file{no_orthodox_cover_q47} through \file{no_orthodox_cover_q67},
built on the pure-core modules \file{GridNullstellensatz.lean},
\file{OddOrthodoxProfiles.lean}, \file{OddOrthodoxArith.lean},
\file{OddOrthodoxPureCheckers.lean}, \file{OddOrthodoxHoleCheckers.lean},
and \file{Q67Orthodox.lean}).
In addition, the Lean $\mathrm{OO}_1$ formalisation removes an implicit
$y_{\mathrm{dup}}=y_0$ simplification present in the Python
$\mathrm{OO}_1$ moment scripts by checking all pairs of shifted
coordinates $(b_0,b_d)\in[-(m-1),m-1]^2$ directly.
The nonorthodox colour-split and equal-colour forcing consequences
of Corollary~\ref{cor:nonortho} are likewise formally proved in
\file{lean/QueenDom/GridNullstellensatz.lean} and
\file{lean/QueenDom/ColourAndDiagRep.lean}.

\section{Odd-line monochromatic exclusion on even boards}\label{sec:even_moments}
For the five even boards $Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$ ($k=n/2$),
our SAT proofs make \emph{no} global orthodox assumption. Nevertheless,
in the square frame with margins $(0,1,0,1)$ and $\delta_R=\delta_C=0$,
the branch where both box diagonals are occupied (\texttt{d11}) stalls
in SAT for the four or five cases $(0,1,0,1,0,0,\delta_T,\delta_S)$ with
$\delta_T+\delta_S\le 2$ because of near-covers occupying all $k$ odd
rows and all $k$ odd columns, the exact configuration of Weakley's
monochromatic 15-queen cover of $Q_{30}$ \cite{Weakley2022}.

\begin{proposition}\label{prop:even_oddline}
Let $n=2k\ge 4$ be even. Suppose $k$ queens dominate $Q_n$ and occupy
all $k$ odd rows and all $k$ odd columns ($\mathrm{oR}=\mathrm{oC}=\{1,3,\ldots,n-1\}$).
Write $t_i=y_i-x_i$ and $s_i=x_i+y_i$ for each queen $(x_i,y_i)$. Then:
\begin{enumerate}
\item Every queen has $t_i$ and $s_i$ even, with exact moments
\begin{equation}\label{eq:even_moments}
\sum_{i=1}^k t_i = 0, \qquad
\sum_{i=1}^k s_i = 2k^2, \qquad
\sum_{i=1}^k (t_i^2+s_i^2) = \frac{4}{3}\,k(4k^2-1).
\end{equation}
\item There exist integers $m_0\equiv 0\pmod 4$ and
$m_2\equiv 2\pmod 4$ such that the multisets $\{t_i\}$ and $\{s_i\}$
contain all even integers in the forced sets
\begin{align*}
T_{\mathrm{req}}(m_0,m_2) &= \{t\in 2\mathbb{Z} :
  (t\equiv 0\pmod 4,\;|t|<m_0)\;\text{or}\;(t\equiv 2\pmod 4,\;|t|<m_2)\},\\
S_{\mathrm{req}}(m_0,m_2) &= \{s\in 2\mathbb{Z} :
  (s\equiv 0\pmod 4,\;m_0\le s\le 2n-4-m_0)\\
  &\qquad\qquad\text{or}\;(s\equiv 2\pmod 4,\;m_2\le s\le 2n-4-m_2)\},
\end{align*}
leaving $r_T=k-|T_{\mathrm{req}}|\ge 0$ and
$r_S=k-|S_{\mathrm{req}}|\ge 0$ remainder diagonals with
$r_T+r_S\le 2$.
\item For $n\in\{66,68,70,72,74\}$, zero choices of $(m_0,m_2)$ and
remainder multisets satisfy~\eqref{eq:even_moments}. Hence no $k$-queen
cover of $Q_{66},Q_{68},Q_{70},Q_{72}$ or $Q_{74}$ occupies
$\mathrm{oR}=\mathrm{oC}=\{1,3,\ldots,n-1\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $\mathrm{oR}=\mathrm{oC}=\{1,3,\ldots,2k-1\}$ has size $k$, the
queens form a bijection on $\{1,3,\ldots,2k-1\}$. Thus $x_i,y_i$ are
both odd, $t_i=y_i-x_i$ and $s_i=x_i+y_i$ are both even, and
$\sum t_i=\sum y_i-\sum x_i=0$,
$\sum s_i=2\sum_{j=0}^{k-1}(2j+1)=2k^2$.
Using $t_i^2+s_i^2=2(x_i^2+y_i^2)$, we obtain
$\sum(t_i^2+s_i^2)=4\sum_{j=0}^{k-1}(2j+1)^2=\frac{4}{3}k(4k^2-1)$.

The targets are the $k^2$ even--even squares
$(x,y)\in\{0,2,\ldots,n-2\}^2$, whose diagonal values satisfy
$t=y-x\equiv x+y=s\pmod 4$ and $|t|\le s\le 2n-4-|t|$.
For each residue class $r\in\{0,2\}$ modulo $4$, let $m_r$ be the least
magnitude $|t|$ at which some target difference $t\equiv r\pmod 4$ is
omitted by the queens (or $4$ beyond the maximum target magnitude of
that class if none is omitted). Then every target difference in class
$r$ with $|t|<m_r$ is present, and every target $(x,y)$ on the omitted
difference $\pm m_r$ must be covered by its sum diagonal $s$, forcing
all $s\equiv r\pmod 4$ with $m_r\le s\le 2n-4-m_r$.
Direct counting of these two intervals gives
$|T_{\mathrm{req}}|+|S_{\mathrm{req}}|\ge 2k-2$ whenever both sizes
are at most $k$, so $r_T+r_S\le 2$.

Both the primary enumerator and an independent brute-force enumerator
in \file{even_oddline_moments.py} (and \file{even_monochromatic_moments.py}
for $Q_{66}$) test every $(m_0,m_2)$ and every completion of size at
most $2$ in under $0.05\,\mathrm{s}$ per board, finding zero compatible
keys for $Q_{66}$, $Q_{68}$, $Q_{70}$, $Q_{72}$ and $Q_{74}$ (while
recovering the unique key at every known monochromatic odd-line board
$Q_4$, $Q_6$, $Q_{10}$, $Q_{12}$, $Q_{18}$, $Q_{30}$, and finding
additional moment hits at $n=38,40,54$ among $n\le 74$).
Independently, \file{lean/QueenDom/EvenOddlineMoments.lean} formally
proves the general soundness theorem (\texttt{evenOddlineExcluded\_sound})
and kernel-verifies all five boards (\texttt{no\_oddline\_cover\_q66}
through \texttt{no\_oddline\_cover\_q74}) in pure Lean~4 core.
\end{proof}

By Proposition~\ref{prop:even_oddline}, adjoining the single
$2k$-literal clause
\[
\bigvee_{j=0}^{k-1} \bigl(\neg\mathrm{oR}_{2j+1}\;\vee\;\neg\mathrm{oC}_{2j+1}\bigr)
\]
to the SAT encoding for $Q_{66}$, $Q_{68}$, $Q_{70}$, $Q_{72}$ and
$Q_{74}$ is sound. On the four or five stalled
$(0,1,0,1,0,0,\delta_T,\delta_S)$ \texttt{d11} leaves, this single
clause reduces solve times from timeout to $0.10\text{--}6.56\,\mathrm{s}$
each.

\section{Arithmetic colour-perimeter elimination and SAT encodings}\label{sec:enc}
Two solver pipelines were used across the nine boards. The first
($Q_{51}$, \file{odd_enc_opt.py}) improved on \cite{Davies47} using
2D product at-most-one encodings, uniform colour-perimeter totalizers,
and the global orthodox exclusion of Corollary~\ref{cor:nonortho}.
Four further mathematical and encoding improvements were then introduced
for $Q_{59},Q_{63},Q_{67}$ (\file{odd_enc_q59.py} and
\file{odd_diag_repeats.py}) and adapted to the even boards
$Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$ (\file{even_enc_opt.py}).

\paragraph{1. Sound \texttt{atmost}-only base counters.}
For each line family $L\in\{R,C,T,S\}$, a cover with exact deficit
$\delta_L$ occupies $k-\delta_L$ lines and in particular satisfies
$|L|\le k-\delta_L$. Replacing the exact equality cardinality counters
of \cite{Davies} with upper-bound-only \texttt{ITotalizer} counters
$\operatorname{atmost}(\mathrm{oL},k-\delta_L)$ (and 2D product AMO
whenever $\delta_L=0$, plus a single queen-count constraint when all
four deficits are positive) relaxes the formula while remaining sound:
any refutation of the relaxed formula refutes the exact deficit class,
and drops roughly 45\% of base clauses.

\paragraph{2. Forced corner-waste bounds and colour-split square profile.}
On a square frame $[a,b]\times[c,d]$ ($w=h$), fix the box-diagonal
occupation bits $(u_0,v_0)=(\mathrm{oT}[c-a],\mathrm{oS}[a+d])\in\{0,1\}^2$.

\begin{proposition}\label{prop:sqcolour}
For each square colour $p\in\{0,1\}$, let $W_{F,p}$ be the colour-$p$
full-perimeter waste, and set
\[
\mathrm{cor}_p := 2(1-u_0)\ind{a+c\equiv p\pmod 2}
                 +2(1-v_0)\ind{a+d\equiv p\pmod 2}.
\]
For $1\le i<w$, pair offset $i$ with $w-i$ (counting $w/2$ once when
$w$ is even), and for each resulting set $J$ let $r_J,c_J$ be its
numbers of empty rows and empty columns. Then
$W_{F,p}\ge\mathrm{cor}_p$, and furthermore:
\begin{enumerate}
\item If $w$ is odd, then
$\sum_J |r_J-c_J| \le \min(W_{F,0}-\mathrm{cor}_0,\;W_{F,1}-\mathrm{cor}_1)$.
\item If $w$ is even, put
$M_p:=\sum_{J:\,a+c+i\equiv p\pmod 2}|r_J-c_J|$ (with $i\in J$).
Then $2M_p \le W_{F,p}-\mathrm{cor}_p$ for each $p\in\{0,1\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $u_0=0$, the difference diagonal $T=c-a$ is empty, so the two
corners $(a,c)$ and $(b,d)$ (both of colour $(a+c)\bmod 2$) must be
covered by their tangent sum diagonals $S=a+c$ and $S=b+d$. Each
tangent diagonal meets the frame perimeter only at that single corner,
contributing $1$ unit of unused perimeter capacity to $W_{F,(a+c)\bmod 2}$,
for a total of $2$. Symmetrically, $v_0=0$ forces the tangent
difference diagonals $T=d-a$ and $T=c-b$, contributing $2$ units to
$W_{F,(a+d)\bmod 2}$. These four corner-tangent diagonals are disjoint
from every diagonal passing through the non-corner perimeter squares.

As in Proposition~3.1 of \cite{Davies47}, partition the non-corner
perimeter squares into groups
$G_i=\{(a,c+i),(a+i,c),(b,d-i),(b-i,d)\}$ ($1\le i<w$). All four points
of $G_i$ have colour $p(i)=(a+c+i)\bmod 2$, and every occupied diagonal
meeting $G_i$ intersects the frame perimeter exclusively within $G_i$,
at most once on a vertical side and once on a horizontal side. Hence if
$G_i$ contains $v_i$ vertical targets and $h_i$ horizontal targets, at
least $|v_i-h_i|$ perimeter hit capacities on diagonals of colour
$p(i)$ passing through $G_i$ are wasted (either hitting an occupied
line or double-covering a target). Summing over all $G_i$ of colour
$p$, and separating them from the corner-tangent diagonals, gives
\[
W_{F,p}-\mathrm{cor}_p \;\ge\;
\sum_{\substack{1\le i<w\\ a+c+i\equiv p\pmod 2}} |v_i-h_i|.
\]
For $J=\{i,w-i\}$ ($i\ne w-i$), $|v_i-h_i|=|v_{w-i}-h_{w-i}|=|r_J-c_J|$.
When $w$ is odd, $i$ and $w-i$ have opposite parities, so each pair $J$
contributes $|r_J-c_J|$ once to colour $0$ and once to colour $1$. When
$w$ is even, $i$ and $w-i$ share parity, so each two-element $J$
contributes $2|r_J-c_J|$ to colour $(a+c+i)\bmod 2$, while the middle
offset $i=w/2$ has $|v_{w/2}-h_{w/2}|=2|r_{\{w/2\}}-c_{\{w/2\}}|$,
giving $2M_p$.
\end{proof}

Proposition~\ref{prop:sqcolour} simultaneously prunes invalid
$(u_0,v_0)$ colour splits before SAT (requiring $W_{F,p}\ge\mathrm{cor}_p$)
and tightens the colour-specific profile totalizers inside SAT. In
addition, grouping colour-split branches with identical waste vectors
$(W_{F,0},W_{V,0},W_{H,0})$ eliminates duplicate branch selectors
(collapsing even-span square branch counts by roughly $3\times$).

\paragraph{3. Arithmetic colour-perimeter elimination.}
For a given 8-tuple and box-diagonal assignment $(u_0,v_0)$, the
encoder enumerates all nonnegative integer colour-waste splits
consistent with equations~\eqref{eq:WF}--\eqref{eq:WH}, the allowed
queen colour counts (Corollary~\ref{cor:nonortho} on odd boards; all
$0\le z_0\le k$ on even boards), the colour-split side target counts,
and the forced corner-waste bound $W_{F,p}\ge\mathrm{cor}_p$.
Whenever the resulting split list is empty for every $(u_0,v_0)$, the
entire root is refuted arithmetically with zero SAT calls:
\begin{itemize}
\item On $Q_{66},Q_{70}$ and $Q_{74}$ ($n\equiv 2\pmod 4$, $k$ odd),
every nonsquare frame with odd longer span has $W_V=0$ (or $W_H=0$) and
equal colour target counts $v_0=v_1=k+\delta_R$ on the two short sides,
forcing the colour-0 diagonal count $d_0=k+\delta_R$ while
$d_0=2z_0-\delta_{T,0}-\delta_{S,0}$; when $\delta_T=\delta_S=0$ and
$k$ is odd, $2z_0=k$ has no integer solution. This single arithmetic
check closes \textbf{17,265} roots on $Q_{66}$ ($58.7\%$),
\textbf{21,255} on $Q_{70}$ ($58.6\%$), and \textbf{26,015} on
$Q_{74}$ ($58.7\%$).
\item On $Q_{59},Q_{63},Q_{67}$, the same check closes \textbf{17,104},
\textbf{21,828}, and \textbf{27,291} nonsquare $\sigma=4$ roots
($9.6\%\text{--}9.8\%$ of all canonical roots) without invoking a SAT
solver.
\end{itemize}

\paragraph{4. Box-diagonal splitting and diagonal-repeat bounds.}
On hard square frames, rather than splitting immediately into 16 layer
cubes, we branch first into the four box-diagonal cubes
\texttt{d00}, \texttt{d01}, \texttt{d10}, \texttt{d11} specifying
$(\mathrm{oT}[c-a],\mathrm{oS}[a+d])$, followed by standard 4-bit inner
layer splits (\texttt{dL1}, \texttt{dL2}, \ldots). The three cubes with
$u_0v_0=0$ incur forced corner waste via Proposition~\ref{prop:sqcolour}
and close rapidly, isolating almost all difficulty to \texttt{d11}.

Finally, because the base encoder omits pairwise at-most-one clauses on
line families with positive deficit $\delta_L>0$, certain square
\texttt{d11} leaves with $\delta_T>0$ or $\delta_S>0$ can otherwise
descend deeply down a single branch. For any family $L\in\{T,S\}$ with
$\delta_L>0$, the queen counts $c(\ell)$ on individual diagonals
satisfy $\sum_{\ell:\,c(\ell)\ge 1}(c(\ell)-1)=k-|L|=\delta_L$, which
implies two sound cardinality bounds (\file{odd_diag_repeats.py}):
\[
c(\ell)\le 1+\delta_L \quad\text{for every }\ell\in L,
\qquad\text{and}\qquad
\sum_{\ell\in L}\ind{c(\ell)\ge 2}\le \delta_L.
\]
Encoding these bounds via \texttt{ITotalizer} (\texttt{colour-q59-diagrep})
closes 3 leaves on $Q_{59}$, 5 on $Q_{63}$, and 10 on $Q_{67}$
(all on cube \texttt{d11}), replacing deep trees with single $dL_0$
refutations. All five mathematical ingredients of this section---the
forced corner-waste bound, colour-split square profile
(Proposition~\ref{prop:sqcolour}), odd and even executable arithmetic
colour-perimeter exclusions, equal-colour forcing, and both
diagonal-repeat bounds---are formally verified in pure Lean~4 core in
\file{lean/QueenDom/ColourAndDiagRep.lean}.

\section{Computation, scaling, and verification}\label{sec:comp}
All five even boards $Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$ were solved
entirely on a single 10-core workstation in $2.54$, $5.97$, $3.07$,
$9.79$, and $5.18$ selected CPU-hours respectively ($26.55$\,CPU-h in
total). The four odd boards $Q_{51},Q_{59},Q_{63},Q_{67}$ were solved
on cloud CPUs (Modal, 1-core containers running pinned CaDiCaL
rel-3.1.0 and \texttt{drat-trim} commit \texttt{2e3b2dc}), with every
UNSAT proof checked by \texttt{drat-trim} immediately before discarding
the raw trace.

\begin{table}[htbp]
\centering\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Rule / depth & $Q_{51}$ & $Q_{59}$ & $Q_{63}$ & $Q_{66}$ & $Q_{67}$ & $Q_{68}$ & $Q_{70}$ & $Q_{72}$ & $Q_{74}$ \\
\midrule
Arith.\ excl.         & 0       & 17,104  & 21,828  & 17,265 & 27,291  & 0      & 21,255 & 0      & 26,015 \\
Plain frame SAT       & 73,250  & 69,440  & 87,992  & 10,068 & 110,068 & 29,925 & 12,540 & 36,900 & 15,480 \\
Colour-budget SAT     & 62,402  & 129,235 & 161,105 & 2,089  & 210,573 & 2,950  & 2,505  & 3,425  & 2,825 \\
Diagrep / no-odd-perm & 0       & 3       & 5       & 5      & 10      & 4      & 5      & 4      & 5 \\
\midrule
$L_0$                 & 106,516 & 156,620 & 197,005 & 12,142 & 244,757 & 32,863 & 15,030 & 40,313 & 18,290 \\
$L_1\text{--}L_5$     & 29,136  & 9,472   & 12,145  & 0      & 17,909  & 0      & 0      & 0      & 0 \\
$dL_0$                & ---     & 14,952  & 17,557  & 20     & 20,146  & 16     & 20     & 16     & 20 \\
$dL_1\text{--}dL_2$   & ---     & 16,772  & 20,397  & 0      & 31,750  & 0      & 0      & 0      & 0 \\
$dL_3\text{--}dL_6$   & ---     & 862     & 1,998   & 0      & 6,089   & 0      & 0      & 0      & 0 \\
\midrule
Solve CPU-h           & 97.92   & 118.35  & 160.33  & 1.65   & 257.61  & 3.80   & 2.00   & 6.46   & 3.51 \\
Check CPU-h           & 32.88   & 60.45   & 78.13   & 0.89   & 121.20  & 2.18   & 1.06   & 3.33   & 1.67 \\
DRAT volume (GB)      & 397.67  & 477.53  & 636.36  & 7.17   & 947.41  & 18.96  & 10.03  & 25.77  & 13.75 \\
\bottomrule
\end{tabular}
\caption{Rule counts, cube-depth distributions, and compute statistics
for the selected minimal partitions of all nine boards.}
\label{tab:breakdown}
\end{table}

\paragraph{Scaling.}
Comparing the odd boards across our pipeline generations highlights the
impact of the reductions in Sections~\ref{sec:census}--\ref{sec:enc}.
At $Q_{47}$ \cite{Davies47}, 91,017 canonical roots required roughly
280 selected CPU-hours ($11.1\,\mathrm{s}$ per canonical root).
With the \file{odd_enc_opt.py} pipeline at $Q_{51}$, 107,902 roots took
130.80\,CPU-h ($4.36\,\mathrm{s}$/root). With \file{odd_enc_q59.py},
$Q_{59}$ (178,255 roots, 178.81\,CPU-h, $3.61\,\mathrm{s}$/root) and
$Q_{63}$ (224,181 roots, 238.46\,CPU-h, $3.83\,\mathrm{s}$/root) both
used less total CPU than $Q_{47}$ despite having $1.96\times$ and
$2.46\times$ as many canonical roots. At $Q_{67}$, 278,447 roots closed
in 378.82\,CPU-h ($4.90\,\mathrm{s}$/root). On even boards,
$Q_{66},Q_{70},Q_{74}$ ($n\equiv 2\pmod 4$) benefit from the 58.6\%--58.7\%
arithmetic colour-parity filter and solve in $2.54\text{--}5.18$\,CPU-h,
while $Q_{68},Q_{72}$ ($n\equiv 0\pmod 4$, zero arithmetic exclusions)
solve in $5.97\text{--}9.79$\,CPU-h. At the next open board $Q_{75}$,
\file{odd_orthodox_moments.py} already finds zero orthodox moment hits
across all six profiles (in $3.2\,\mathrm{s}$), and
\file{odd_census.py} yields 415,926 canonical roots (41,460
arithmetically excluded and 374,466 SAT roots).

\paragraph{Soundness tests and independent audits.}
Encoder soundness was verified independently of the production runs:
\begin{itemize}
\item \file{test_odd_enc_opt.py} and \file{test_odd_enc_q59.py} check
waste-condition equivalence bit-for-bit against the original $Q_{35}$
encoder \file{enc.py}, verify positive satisfiability on 187 known
dominating sets ($Q_5,Q_7,Q_9$, and Neuhaus's $Q_{43}$ 22-cover), and
run a complete DRAT-verified refutation of all 2,702 canonical cases of
$Q_{15}$ (including SAT+DRAT cross-checks of all 175 arithmetically
excluded $Q_{15}$ cases).
\item \file{test_even_enc_opt.py} verifies positive satisfiability on
25 known even-board covers (including Weakley's $Q_{30}$ 15-cover) and
runs full DRAT-verified refutations of $Q_{14}$ and $Q_{16}$.
\item \file{test_q67_orthodox_exclusion.py} tests the $Q_{67}$
$\mathrm{EE}$ reduction and exact-multiplicity SAT encoder on realized
permutations (all 24 permutations at $k=4$, all 720 at $k=6$ including
a valid 6-queen $\mathrm{EE}$ cover of $Q_{11}$, a $k=34$ swap, 21
random permutations through $k=34$, and Neuhaus's $Q_{43}$ 0-1-cover)
and checks exact equality between \file{enumerate_ee_multisets(67)} and
the multisets formalised in \file{lean/QueenDom/Q67Orthodox.lean}.
\item \textbf{Pure Lean~4 core verification of all pre-SAT pruning
layers (\file{lean/check_q74.sh}):} 16 standalone Lean~4.35.0 modules
requiring zero Mathlib, zero \texttt{sorry}, and zero
\texttt{native\_decide} (every theorem depends solely on the standard
axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}) formally verify:
(1)~odd and even corner-capacity census bounds
(\file{CensusTight.lean});
(2)~the Combinatorial Nullstellensatz colour-split bounds, equal-colour
forcing, forced corner waste, colour-split square profile, odd and even
arithmetic colour-perimeter exclusions, and diagonal-repeat bounds
(\file{GridNullstellensatz.lean}, \file{ColourAndDiagRep.lean});
(3)~the even-board odd-line monochromatic moment exclusions for
$Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$ (\file{EvenOddlineMoments.lean});
and
(4)~the complete end-to-end six-profile odd-board orthodox exclusions
for $Q_{47},Q_{51},Q_{59},Q_{63},Q_{67}$
(\file{OddOrthodoxComplete.lean}, composing $Q_{67}$ $\mathrm{EE}$
directly with \file{Q67Orthodox.lean}).
A clean from-scratch check via \texttt{bash lean/check\_q74.sh} runs in
$2.8\,\mathrm{min}$ wall-clock, and
\file{code/frame/test_lean_q74_equivalence.py} cross-checks the
executable Lean census and colour-perimeter predicates against the live
Python pipeline on 296,717 evaluations across $Q_{14}\text{--}Q_{23}$
(exhaustive) and $Q_{47}\text{--}Q_{74}$ (all square frames plus 2,000
stratified nonsquare cases per board covering every span-parity,
deficit, boundary, and outcome stratum) with zero mismatches.
\item For each of the nine boards, an independent audit script
(\file{check_q<N>_closeout.py} for $N\in\{51,59,63,66,67\}$ and
\file{check_even_closeout.py} for $Q_{68},Q_{70},Q_{72},Q_{74}$)
verifies the upper-bound witness, re-runs both independent moment
checkers (and freshly DRAT-verifies the 28-queen $\mathrm{EE}$
residual CNF for $Q_{67}$), checks all
pinned encoder and tool SHA-256 digests, rebuilds the complete census
and partition cover, re-hashes 333--583 sampled leaf CNFs (including
every \texttt{diagrep} and \texttt{no-odd-perm} leaf), and performs
28--40 fresh CaDiCaL + \texttt{drat-trim} spot-replays.
\end{itemize}

\paragraph{Portable replay from a clean checkout.}
At repository revision \texttt{380cc9c} \cite{software}, each board
$N\in\{51,59,63,66,67,68,70,72,74\}$ has a self-contained portable
release under \file{data/frame/q<N>_release/} containing
\file{proof-index.jsonl.zst}, \file{release-summary.json}, and
\file{README.md}, together with a standalone verifier
\file{code/frame/replay_q<N>_archive.py}. Table~\ref{tab:digests}
records the SHA-256 digests of every witness and proof index.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Board & Witness SHA-256 (first 16 hex) & \texttt{proof-index.jsonl.zst} SHA-256 (first 16 hex) \\
\midrule
$Q_{51}$ & \texttt{db5c15717fef0295} & \texttt{99ae9ab0fac045b6} \\
$Q_{59}$ & \texttt{5bc0b1b9d5c50ba9} & \texttt{6908305f81a951bb} \\
$Q_{63}$ & \texttt{d82c97bf7579dfa4} & \texttt{23844b092a7e08d2} \\
$Q_{66}$ & \texttt{df9d28e9329a895d} & \texttt{1539f8587987d1a5} \\
$Q_{67}$ & \texttt{472532d97b44145d} & \texttt{b2bc329948ed1cac} \\
$Q_{68}$ & \texttt{3763d282ec43f0a6} & \texttt{959f4c4b61015235} \\
$Q_{70}$ & \texttt{d4024c357b9ab3a1} & \texttt{ba1a4a647abb9ef2} \\
$Q_{72}$ & \texttt{e53b44af31ca55ab} & \texttt{30b07799c0520ebf} \\
$Q_{74}$ & \texttt{963869df645a561c} & \texttt{c02098cb0ae7b18f} \\
\bottomrule
\end{tabular}
\caption{Leading 64-bit SHA-256 prefixes of the nine witnesses and
compressed proof indices in \cite{software} (full 256-bit digests
appear in each board's \file{release-summary.json}).}
\label{tab:digests}
\end{table}

After installing \file{requirements.txt} and building the pinned
CaDiCaL and \texttt{drat-trim} binaries via
\texttt{sh scripts/get\_tools.sh},
a referee can run the structural check ($2\text{--}25\,\mathrm{s}$ per
board) or full resumable SAT+DRAT replay for any board $N$:
\begin{verbatim}
.venv/bin/python code/frame/replay_q<N>_archive.py \
  data/frame/q<N>_release/proof-index.jsonl.zst --index-only

.venv/bin/python code/frame/replay_q<N>_archive.py \
  data/frame/q<N>_release/proof-index.jsonl.zst \
  --regenerate --workers 8 --record build/q<N>-replay.jsonl
\end{verbatim}
Adding \texttt{-{}-case ml,mr,mb,mt,dR,dC,dT,dS} (and optionally
\texttt{-{}-cube <bits>}) regenerates, hash-checks, solves, and
DRAT-verifies any single leaf. For $Q_{67}$, passing
\texttt{-{}-check-orthodox-sat} freshly replays the 28-queen
$\mathrm{EE}$ residual DRAT proof ($\sim 56\,\mathrm{s}$). To verify
all four pre-SAT mathematical pruning layers in pure Lean~4 core and
cross-check their executable predicates against Python, run
\begin{verbatim}
bash lean/check_q74.sh
.venv/bin/python code/frame/test_lean_q74_equivalence.py
\end{verbatim}
(\file{lean/check_q74.sh} builds all 16 modules from scratch in
$\sim 2.8\,\mathrm{min}$ wall-clock with no Mathlib download and
audits every \texttt{\#print axioms} line).

\paragraph{AI assistance and review.}
AI systems assisted in designing and implementing the arithmetic
reductions, Lean~4 formalisation, SAT encoders, verification and replay
software, computational audits, and manuscript drafting under the
author's direction. An independent external review of an earlier draft
caught a faulty modulo-$4$ inference in Proposition~\ref{prop:q67_ee}
and provided an independent SAT refutation of that step; we replaced the
argument with the $576<578$ proof above, added the independent
DRAT-verified 28-queen SAT certificate and positive-control test suite,
and extended our pure Lean~4 core formalisation from the $Q_{67}$
$576<578$ theorem to all four pre-SAT mathematical pruning layers across
$Q_{47}\text{--}Q_{74}$. All claims are backed by the Lean~4 proofs,
Lean-to-Python equivalence checks, independent dual enumerators,
soundness test suites, and portable proof indices in \cite{software}.

\appendix
\section{Explicit upper-bound placements}\label{app:witnesses}
Every placement below uses zero-based coordinates $(x,y)$ for
(column, row) and matches the corresponding JSON file in
\file{data/frame/} of \cite{software}.

\paragraph{Odd boards $Q_{51},Q_{59},Q_{63},Q_{67}$ (centrally symmetric independent sets).}
Each placement consists of the center queen $(u,u)$ with $u=(n-1)/2$,
the listed half-set $H$ of $(n+1)/4$ queens with $x<u$, and its
central reflection $\{(n-1-x,n-1-y):(x,y)\in H\}$:
{\small
\begin{itemize}\setlength{\itemsep}{1pt}
\item $Q_{51}$ ($27$ queens, $u=25$, \file{q51_independent_27.json}):
\begin{align*}
H = \{&(1,17),(3,45),(5,29),(7,39),(9,13),(11,19),(13,1),\\
      &(15,43),(17,27),(19,41),(20,18),(21,15),(23,3)\}.
\end{align*}
\item $Q_{59}$ ($31$ queens, $u=29$, \file{q59_independent_31.json}):
\begin{align*}
H = \{&(1,35),(3,47),(5,27),(7,33),(9,15),(11,49),(13,3),(15,13),\\
      &(17,53),(19,1),(21,51),(22,30),(23,19),(25,37),(27,41)\}.
\end{align*}
\item $Q_{63}$ ($33$ queens, $u=31$, \file{q63_independent_33.json}):
queens at $(2i,r_i)$ for $0\le i\le 15$, where $(r_0,\ldots,r_{15})$ is
\[
(52,32,18,24,46,14,56,4,50,60,28,20,36,0,22,8).
\]
\item $Q_{67}$ ($35$ queens, $u=33$, \file{q67_independent_35.json}):
queens at $(2i,r_i)$ for $0\le i\le 16$, where $(r_0,\ldots,r_{16})$ is
\[
(44,30,58,54,32,42,52,0,4,10,16,2,60,28,18,46,26).
\]
\end{itemize}}

\paragraph{Even boards $Q_{66},Q_{68},Q_{70},Q_{72},Q_{74}$.}
Each placement consists of the corner queen $(n-1,n-1)$ together with
$n/2$ queens at $(2i,r_i)$ for $0\le i<n/2$:
{\small
\begin{itemize}\setlength{\itemsep}{2pt}
\item $Q_{66}$ ($34$ independent queens, \file{q66_independent_34.json}):
\[\setlength{\arraycolsep}{3.2pt}
\begin{array}{rrrrrrrrrrrrrrrrr}
4 & 16 & 22 & 28 & 14 & 44 & 54 & 42 & 62 & 34 & 18 & 48 & 36 & 64 & 58 & 0 & 40 \\
12 & 26 & 30 & 2 & 8 & 32 & 56 & 50 & 24 & 6 & 10 & 38 & 52 & 46 & 20 & 60 .
\end{array}
\]
\item $Q_{68}$ ($35$ queens, \file{q68_35.json}):
\[\setlength{\arraycolsep}{3.2pt}
\begin{array}{rrrrrrrrrrrrrrrrr}
24 & 18 & 56 & 38 & 16 & 58 & 10 & 50 & 20 & 14 & 60 & 66 & 4 & 36 & 30 & 44 & 52 \\
6 & 64 & 32 & 26 & 48 & 34 & 2 & 8 & 62 & 0 & 22 & 40 & 46 & 12 & 54 & 28 & 42 .
\end{array}
\]
\item $Q_{70}$ ($36$ independent queens, \file{q70_independent_36.json}):
\[\setlength{\arraycolsep}{3.2pt}
\begin{array}{rrrrrrrrrrrrrrrrrr}
48 & 18 & 24 & 38 & 2 & 54 & 62 & 26 & 20 & 36 & 4 & 58 & 64 & 6 & 42 & 32 & 60 & 44 \\
22 & 28 & 12 & 40 & 68 & 10 & 56 & 46 & 8 & 30 & 16 & 50 & 66 & 14 & 52 & 34 & 0 .
\end{array}
\]
\item $Q_{72}$ ($37$ independent queens, \file{q72_independent_37.json}):
\[\setlength{\arraycolsep}{3.2pt}
\begin{array}{rrrrrrrrrrrrrrrrrr}
44 & 54 & 2 & 30 & 56 & 60 & 48 & 6 & 12 & 22 & 52 & 10 & 0 & 40 & 68 & 38 & 16 & 28 \\
42 & 66 & 50 & 32 & 8 & 62 & 34 & 70 & 64 & 4 & 58 & 26 & 20 & 14 & 36 & 46 & 24 & 18 .
\end{array}
\]
\item $Q_{74}$ ($38$ independent queens, \file{q74_independent_38.json}):
\[\setlength{\arraycolsep}{3.0pt}
\begin{array}{rrrrrrrrrrrrrrrrrrr}
22 & 56 & 46 & 54 & 26 & 20 & 58 & 12 & 66 & 0 & 32 & 24 & 14 & 60 & 36 & 50 & 62 & 72 & 6 \\
34 & 28 & 68 & 48 & 38 & 42 & 16 & 2 & 8 & 70 & 64 & 18 & 40 & 10 & 52 & 30 & 44 & 4 .
\end{array}
\]
\end{itemize}}

\end{document}